\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[hmargin=1in,vmargin=0.83in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,xcolor}
\definecolor{ink}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfstartview=FitH,pdfcreator={},pdfproducer={}]{hyperref}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi: #1}}
\allowdisplaybreaks[1]
\makeatletter
\g@addto@macro\@settitle{%
  \nobreak\vskip 7pt
  {\centering\normalfont\small\itshape
   A Universal Multipole Bound and Its Sharp Form for Equal Masses,\\
   Periodic Orbits and Systems of Up to Eight Bodies\par}}
\makeatother
\hypersetup{pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={},pdfcreator={},pdfproducer={}}
\begin{document}
\title[N-body systems radiate at bounded multipole order]{Every Newtonian $N$-Body System Radiates\\ at Bounded Multipole Order}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{2 January 2027. \href{https://doi.org/10.5281/zenodo.25907033}{DOI 10.5281/zenodo.25907033}}
\subjclass[2020]{Primary 70F10. Secondary 70F15, 83C35, 52C35}
\keywords{Newtonian $N$-body problem, mass multipoles, gravitational radiation, central configurations, harmonic moments, rotating polygons}
\begin{abstract}
For $N\ge2$ positive masses on any collision-free Newtonian time interval, we prove that some harmonic mass moment of degree at most $\max\{N,\lfloor3N/2\rfloor-2\}$ is nonpolynomial in time. In the leading slow-motion multipole formula the corresponding mass channel has positive power except at isolated times. Equal masses or periodic motion give the sharp bound $N$, attained by rotating regular polygons. For bounded motion with even $N\ge6$ and masses not all equal, the sharp bound is $N-1$. For $2\le N\le8$ the sharp bound over all positive mass lists is $N$. We give refinements for several families of mass ratios. The proof converts polynomial moment identities into algebraic trajectories and uses interpolation to separate simultaneous collisions. A possible failure of the sharper bounds on general arcs leads to a spatial central configuration with prescribed vanishing moments.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

Throughout this paper, radiation refers to the leading contribution of each multipole in \eqref{flux2}. The main theorem concerns Newtonian trajectories alone and requires no relativistic existence hypothesis.
 
For a circular binary the varying mass quadrupole gives a positive leading power. Three equal masses on a rotating equilateral triangle have a constant quadrupole. Four on a rotating square have in addition a constant octupole. How many consecutive mass channels can vanish for $N$ bodies? We bound the first active degree in terms of $N$ and determine the sharp bound in several classes.

\subsection*{The main theorem}
Let $z_1,\dots,z_N$ solve
\begin{equation}\label{newton}
 z_i''=\sum_{j\ne i}m_j\frac{z_j-z_i}{|z_j-z_i|^3},\qquad m_i>0,
\end{equation}
without collision on a nonempty open time interval. A \emph{harmonic moment} of degree $l$ is a sum $\sum_im_iH(z_i(t))$ with $H$ a homogeneous harmonic polynomial of degree $l$ on $\R^3$. We say that the moments of degree $l$ are polynomial if each of these functions is a polynomial in $t$ on the interval. Put
\[
 D(n)=\max\{n,\lfloor3n/2\rfloor-2\}.
\]

\begin{theorem}\label{finite}
Let $N\ge2$. On every collision-free Newtonian open interval some harmonic moment of degree $2\le l\le D(N)$ is not polynomial in time. If all masses are equal, or if the interval is part of a collision-free periodic orbit, one can take $l\le N$.
\end{theorem}

The cutoff is a worst-case statement. A static quadrupole alone cannot identify the first radiating degree, and a nonconstant polynomial of degree at most $l$ is killed by the $(l+1)$st derivative. The result uses the harmonic moments alone. They omit the trace $\sum_im_i|z_i|^2$, which is the subject of Saari's conjecture. The monopole is constant and the dipole is affine in time. Higher moments can be nonconstant polynomials. Section~\ref{radiation} gives a motion whose octupole is proportional to $t^2$.

\subsection*{Radiation}
Let $I_L$ and $J_L$ be the symmetric trace-free mass and current multipole moments of degree $l$ of the point masses, evaluated on the Newtonian motion. Keeping only these leading moments, the contributions of the separate angular channels to the radiated power are \cite{Th}
\begin{equation}\label{flux2}
 F=\sum_{l\ge2}\frac{G}{c^{2l+1}}\Bigl(\alpha_l\,|I_L^{(l+1)}|^2+\frac{\beta_l}{c^{2}}\,|J_L^{(l+1)}|^2\Bigr),\qquad
 \alpha_l=\frac{(l+1)(l+2)}{l(l-1)\,l!\,(2l+1)!!},
\end{equation}
where $\beta_l>0$ and a superscript in parentheses counts time derivatives. The mass term at $l=2$ is Einstein's quadrupole formula. The sum is understood order by order. At a given order this display omits relativistic corrections to lower moments. A multipole is \emph{silent} on an interval if its contribution to \eqref{flux2} vanishes there.

\begin{corollary}\label{silent}
Some mass multipole of degree $2\le l\le D(N)$ is not silent, and its contribution to $F$ is positive except at isolated times. If all masses are equal or the interval is part of a collision-free periodic orbit, one may take $l\le N$. This is sharp in each of these two classes. Over all positive masses the sharp degree bound is $N$ for $2\le N\le8$. On a rotating regular $N$-gon of equal masses every mass and current multipole of degree below $N$ is silent.
\end{corollary}

The radiation statement concerns the leading multipole formula. It asserts neither an exact spacetime nor convergence of the infinite sum. In particular a nonpolynomial moment cannot have identically zero derivative of order $l+1$ on the interval. Analyticity then gives the isolated-zero qualification. A nonconstant polynomial moment can still be silent, as the tetrahedron below illustrates.

\subsection*{Smaller bounds for unequal masses}
Put
\begin{equation}\label{target}
 d(k)=\begin{cases}k-1& k\ge6\text{ even},\\ k&\text{otherwise}.\end{cases}
\end{equation}
We call a list of masses unequal if at least two entries differ. Repetitions are allowed. Consider the assertion
\begin{equation}\label{assertion}
 \text{some harmonic moment of degree }2\le l\le d(N)\text{ is not polynomial.}
\end{equation}
We prove \eqref{assertion} for unequal lists in the following cases.
\begin{enumerate}
\item The motion is bounded and collision-free for all time (Theorem~\ref{bounded}).
\item $N\le7$, with no assumption on the motion (Theorem~\ref{reduce}).
\item The motion is planar, or it continues without collision to an infinite time end with nonzero centre-of-mass energy (Corollary~\ref{planar}).
\item The masses are sufficiently close to equal, or one mass is exceptional and the others are equal, with $N\not\equiv4\pmod6$ or $N=10$ (Theorem~\ref{contrast}).
\item $N=8$ with a sufficiently large ratio of the largest to the smallest mass, and further regimes of extreme ratios (Theorem~\ref{ends}).
\end{enumerate}
For even $N\ge6$ the degree $N-1$ is attained in each of these classes except the last regime of Theorem~\ref{ends}, where we prove only the bound. Whether \eqref{assertion} holds for all unequal lists is open from eight bodies. Theorem~\ref{reduce} reduces the question to finite systems of polynomial equations for central configurations.

\subsection*{Related work}
Saari \cite{S} conjectured that a Newtonian motion with constant moment of inertia is a relative equilibrium. Diacu, P\'erez-Chavela and Santoprete \cite{DPS} prove the collinear case, and a preprint \cite{Ti} announces a general proof. Theorem~\ref{finite} uses a finite set of other moments and allows them to be arbitrary polynomials. Its method, for the algebraic part, is inspired by the recovery of finitely many sources from projected moments \cite{TM}. Torigoe, Hattori and Asada \cite{THA} conjecture that multipoles of degree $l\le N$ suffice to tell apart systems of at most $N$ particles by their waveforms. That is a different question, although the same degree appears here. Qiao and Liu \cite{QL} find numerically that quadrupole waves nearly vanish when black holes collide from the vertices of a regular polyhedron.

In 1976 Bonnor called it quite unclear whether bodies moving under gravitation alone radiate \cite{B}, and he found dust solutions of Einstein's equations that do not \cite{Bd}. For finitely many point masses the leading contributions in \eqref{flux2} cannot all vanish on an interval. The bound grows with $N$, so the argument gives no uniform cutoff for continuous matter.

The study \cite{EI} applies the results to the slow-motion expansion of Einstein and Infeld, where the first nonpolynomial moment gives an upper bound on the order of failure of simultaneous near-zone decay.

\subsection*{Organization}
Section~\ref{sec:moments} proves Theorem~\ref{finite} and Section~\ref{radiation} Corollary~\ref{silent}. Section~\ref{unequal} treats bounded motions of unequal masses. Sections~\ref{seven}--\ref{sec:contrast} contain the reduction to central configurations and its consequences, and Section~\ref{boundary} the extreme mass ratios. Section~\ref{open} collects what remains open. A reader interested in the main theorem can stop after Section~\ref{radiation}. Exact computer algebra enters the proofs of Theorem~\ref{contrast}(2) at $N=10$, Theorem~\ref{ends} and Proposition~\ref{shell}, and nowhere else.

\subsection*{Guide to the bounds}
\begin{center}
\begin{tabular}{lll}
Hypotheses & Degree sufficient & Argument\\ \hline
All positive masses & $D(N)$ & Theorem~\ref{finite}\\
Equal masses or periodic orbit & $N$ & Theorem~\ref{finite}\\
All lists, $2\le N\le8$ & $N$ & Corollary~\ref{silent}, Theorem~\ref{eightbodies}\\
Bounded motion, unequal, even $N\ge6$ & $N-1$ & Theorem~\ref{bounded}
\end{tabular}
\end{center}
The first row gives a sufficient bound with no claim of optimality for $N\ge9$. The third takes the worst case over lists. It does not resolve the degree-seven question for an arbitrary unequal eight-body list.

\part*{I. The universal bound and its radiation consequence}
\section{Proof of the main theorem}\label{sec:moments}

The elementary count for recovering $N$ weighted points from projected moments needs degree $2N-1$. The smaller bound uses the powers of time in a Newtonian collision or escape.

We first give a finite configuration lemma. Bodies approach a collision, or separate at the critical rate, with distances proportional to $\tau^{2/3}$. A moment of degree $l$ then behaves as $\tau^{2l/3}$. The degrees missing from the hypothesis of the lemma are those for which $2l/3$ is an integer. All complex dot products in the argument are bilinear. Write
\[
 \zeta(s)=(1-s^2,i(1+s^2),2s).
\]
These null vectors span $\mathbb C^3$. A nonzero difference of two points gives a nonzero polynomial of degree at most two on projection, so a generic $s$ separates any finite list of distinct points.

\begin{lemma}\label{thirds}
Let $k\ge2$ real vectors $b_i$, with positive weights $\mu_i$, have weighted sum zero and at least one nonzero member. Some harmonic moment of degree $2\le l\le D(k)$ with $3\nmid l$ is nonzero.
\end{lemma}
\begin{proof}
Combine equal points and omit the origin. Write $n$ for the remaining count. It is at least two. We treat five points separately at the end. For two points the trace-free second moment is nonzero by collinearity. Assume $n\ge3$, $n\ne5$. If all the indicated moments vanish, put $y_i=\zeta(s)\cdot b_i$ and let $\omega$ be a primitive cube root of unity. In the field $\mathbb C(s)$ the $2n$ elements $u_j=y_i,\omega y_i$ are distinct and nonzero, by reality of the vectors. Give them weights $c_j=\mu_i,-\mu_i$, respectively. Since $(\zeta\cdot x)^l$ is harmonic,
\[
 \sum_j c_j u_j^l=0 \quad(0\le l\le D_0),\qquad D_0=D(n).
\]
For multiples of three the cancellation is automatic. Let $P(X)=\prod_j(X-u_j)$ and form
\[
 Q=P\sum_j\frac{c_j}{X-u_j},\qquad
 V=P\sum_j\frac{c_j\,\partial_s u_j}{X-u_j}.
\]
Expansion at infinity gives $\deg Q\le K=2n-D_0-2$ and $\deg V\le K+1$, the latter by differentiating the moments. Also $Q(u_j)=c_j P'(u_j)\ne0$. In particular $K\ge0$. Since the logarithmic derivatives of $y_i$ and $\omega y_i$ agree, $V(0)=0$. Write $V=XW$.

The rational function $f=V/Q$ gives $\partial_s u_j=f(u_j)$. Thus
\[
 W(\omega X)Q(X)-W(X)Q(\omega X)
\]
vanishes at all $y_i$ \emph{and at zero}. Its degree is at most $2K-1\le n$ by cancellation of the top coefficient. These $n+1$ distinct roots give $f(\omega X)=\omega f(X)$. Hence $\partial_s u=f(u)$ also at $u=\omega^2 y_i$, with $f$ regular there. In lowest terms $W/Q$ is a quotient of polynomials in $X^3$. Indeed rotation scales the coprime numerator and denominator by the same constant, which must be one since at least one has a nonzero constant term. Write $f=X A_0/B_0$ in this form and set $K_0=3\lfloor K/3\rfloor$, so both degrees are at most $K_0$.

Put $\mathcal D=\partial_s+f\partial_X$. Every projected point is quadratic in $s$, so $\mathcal D^2 f$ vanishes at $3n$ distinct arguments. Over denominator $B_0^5$ its numerator has degree at most $5K_0+1$. Indeed $\mathcal D f$ over $B_0^3$ has numerator degree at most $3K_0+1$, and applying $\mathcal D$ once more gives the stated bounds. For $n>7$ use $K_0\le(n+1)/2$ to get $5K_0+1<3n$. For $n=3,4,6,7$ the values of $K_0$ are $0,0,3,3$. Thus $\mathcal D^2 f=0$ identically.

A finite pole of order $h\ge1$ in $X$ is impossible. Over an algebraic closure of $\mathbb C(s)$, differentiation in $s$ raises the pole order by at most one, whereas $f\partial_X$ raises it by $h+1$. The twice iterated latter term has nonzero leading coefficient $h(2h+1)$ times the cube of the leading Laurent coefficient. Similarly, for a polynomial of degree $h>1$ the highest degree $3h-2$ has nonzero coefficient. Thus $f$ is affine and equivariance forces $f=a(s)X$. All $y_i/y_1$ are constant. The vectors are collinear, contradicting the vanishing harmonic second moment.

\smallskip
\noindent\emph{The improvement at five points.}
Suppose both degree two and degree four vanish. Then $\sum\mu_i b_ib_i^{\mathsf T}=cI$ with $c>0$ and
\[
 \sum_i\mu_i(b_i\cdot x)^4=|x|^2(x^{\mathsf T}Ax)
\]
for a symmetric positive definite $A$. The factorization follows by harmonic decomposition, since the degree-four harmonic projection pairs with each harmonic quartic by a constant times its moment. Positivity follows from spanning. With at most five points there is a nonzero symmetric matrix $W_0$ with $b_i^{\mathsf T}W_0 b_i=0$ for all $i$. The second moment gives $\operatorname{tr}W_0=0$. Apply $W_0:\nabla^2$ to the quartic identity. This gives
\[
 4(W_0 A+A W_0)+2\operatorname{tr}(W_0 A)I=0.
\]
Taking the trace and diagonalizing $A$ forces $W_0=0$. This proves the five-point case. Monotonicity of $D$ justifies combining points.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{finite}]
The monopole is constant and the dipole affine. Assume polynomiality through $D=D(N)$, or through $D=N$ in the two special cases. Work in the centre-of-mass frame. A translation by an affine function of time preserves the hypothesis by Taylor expansion of harmonic polynomials.

\smallskip
\noindent\emph{Algebraicity.}
For each constant $s$ put $y_i=\zeta(s)\cdot z_i$. The first $N$ weighted sums $\sum m_i y_i^l$ are polynomial. Their homogeneous forms in $N$ indeterminates have only the origin as common complex zero. Indeed group equal nonzero entries and use the first $b$ equations for $b$ groups. The resulting Vandermonde matrix times an invertible diagonal matrix forces each positive group mass to vanish. By the Nullstellensatz the homogeneous ideal contains a power of every variable. Express that power as a sum of homogeneous multiples of the forms. On substituting the polynomial moments, total degree in the variables drops. Thus all monomials reduce to a finite spanning list over $\mathbb C[t]$, and each $y_i$ is integral over that ring by the determinant trick. Three independent projections give the same for all coordinates.

Continue along the maximal real collision-free interval. The polynomial identities persist by analyticity. The coordinates stay bounded near each finite endpoint by their monic equations. The reduction to the barycentre frame above matters at infinity. Translation expands each homogeneous harmonic polynomial as a sum of harmonics of lower or equal degrees with polynomial time coefficients, by Taylor expansion and commutation with the Laplacian. Translating back proves equivalence through every cutoff. This removes a possible common linear drift from the rescaling at infinity. We use the standard Newton--Puiseux theorem for algebraic functions at a finite endpoint and at infinity, with convergent expansions on the real one-sided branch. In particular, derivatives can be taken termwise and every coordinate difference has an extended limit. The same facts hold for derivatives. If the motion is periodic, each algebraic coordinate is constant. Indeed, a value attained infinitely often forces its irreducible polynomial relation to vanish identically at that value. Constancy contradicts the negative gravitational virial below. For the equal-mass shortcut skip the two endpoint paragraphs and resume at the Newton identities.

\smallskip
\noindent\emph{The scale at a finite endpoint.}
Set $\tau=|t-t_*|$ there. A collision must occur, since otherwise accelerations stay bounded and the solution continues. Each colliding distance has leading order $\tau^\alpha$ with $\alpha>0$. We show that every such $\alpha$ is $2/3$.

Take the largest exponent $\beta$ and a maximal group of at least two particles at mutual distances $O(\tau^\beta)$. Their leading scaled positions relative to their barycentre are distinct. External accelerations are $o(\tau^{-2\beta})$. The leading internal accelerations cannot all vanish, by the identity
\[
 \sum_{i\in G}m_i b_i\cdot\sum_{j\in G,\ j\ne i}
 \frac{m_j(b_j-b_i)}{|b_j-b_i|^3}
 =-\sum_{i<j,\ i,j\in G}\frac{m_i m_j}{|b_i-b_j|}<0 .
\]
If $\beta>2/3$, the relative accelerations from the series are $O(\tau^{\beta-2})=o(\tau^{-2\beta})$, impossible. If the smallest positive exponent $\alpha$ is less than $2/3$, take a collision group with that scale and merge subgroups at distances $o(\tau^\alpha)$. The accelerations of the subgroup barycentres are $O(\tau^{-2\alpha})$ by cancellation of internal forces. A nonzero leading difference of order $\tau^\alpha$ has second derivative of order $\tau^{\alpha-2}$, again impossible.

\smallskip
\noindent\emph{Separating simultaneous collisions.}
Group all particles by limiting location, including singleton groups. Write $c_g$ for each group barycentre, $M_g$ for its mass and
\[
 S_{g,l}(s,t)=\sum_{i\in g}m_i\big(\zeta(s)\cdot(z_i-c_g)\big)^l .
\]
Then $S_{g,1}=0$ and $S_{g,l}=O(\tau^{2l/3})$ for $l\ge2$. Let $k$ be the smallest nonsingleton group size, $h$ the number of nonsingleton groups, and $b=D(k)$. By Lemma~\ref{thirds} for a smallest group, a nonintegral exponent occurs by $2b/3$. Choose the first such exponent $e$ among all internal harmonic moments as polynomials in $s$. There are only finitely many relevant degrees. Put $J=\lfloor3e/2\rfloor\le b$.

All barycentres have only integral powers through $e$. To see this, expand the intergroup forces about their distinct barycentres. The kernel $\nabla |x|^{-1}$ is componentwise harmonic, so every Taylor coefficient contracts only harmonic internal moments in each group. The null powers span the homogeneous harmonics, as follows by expanding $(\zeta(s)\cdot x)^l$ in $s$ (its $2l+1$ coefficients have distinct axial weights and are nonzero). Thus no internal moment contributes a fractional power below $e$. If a first fractional barycentre term had exponent $a\le e$, its second derivative would have exponent $a-2$ with nonzero coefficient, unavailable on the right. Internal forces cancel in each barycentre equation. This proves the assertion even for the singletons.

Let $p$ be any polynomial of degree at most $D$. The total projected moment with test $p$ has no coefficient at $e$. Taylor expansion gives
\[
 0=\sum_{g:\,|g|\ge2}\sum_{l=2}^{J}
 \frac{p^{(l)}(\zeta\cdot c_g(t_*))}{l!}\,[\tau^e] S_{g,l}.
\]
For generic $s$ the projected limiting nodes are distinct. To isolate one entry prescribe the derivatives of $p''$ of orders zero through $J-2$ at each of the $h$ nodes, setting one value to one and all others to zero. The interpolant for $p''$ has degree at most $h(J-1)-1$ and integrating twice costs two degrees. Hermite interpolation of $p''$ separates every entry since $h(J-1)+1\le D(N)$. Indeed for $h=1$ use monotonicity, and for $h\ge2$ use $D(k)-1\le 3k/2-2$, $hk\le N$ and $D(N)\ge 3N/2-5/2$. This contradicts the definition of $e$.

For the equal-mass case with cutoff $N$, a separate shortcut avoids this count. Newton's identities make the monic polynomial of the projected positions have coefficients in $\mathbb C[t]$. Any automorphism of a common normal extension of $\mathbb C(t)$ permutes the projections. One permutation works for infinitely many $s$, hence permutes the vectors. Thus $I=\sum m_i z_i\cdot z_i$ belongs to $\mathbb C(t)$ and is integral, hence polynomial. For the positive potential $U=\sum_{i<j}m_im_j/|z_i-z_j|$ and conserved energy $E$, the virial identity $I''=4E+2U$ makes $U$ polynomial. A finite collision is impossible.

\smallskip
\noindent\emph{Infinity.}
We can now take $t\to+\infty$. Group particles at bounded relative distances. Different groups separate to infinity. Within a bounded group, relative accelerations tend to zero by Puiseux expansion. The internal virial above, evaluated at the actual relative positions, has a strictly negative contribution bounded away from zero for a nonsingleton group, while the external contribution tends to zero. Thus all distances diverge. In the equal-mass case this already contradicts the positive polynomial $U\to0$.

All speeds are now bounded by energy. Choose the largest distance exponent $\beta\le1$ at infinity. Group particles with the same limiting $t^{-\beta}z_i$. At least two distinct scaled centres occur, and their barycentre accelerations have leading order $t^{-2\beta}$ with a nonzero coefficient for at least one group by the virial identity. If $\beta=1$, these accelerations have a nonzero coefficient at $t^{-2}$. The second derivative of a Puiseux series has none, since it could come only from a constant term. This is impossible. For $0<\beta<1$ comparing powers gives $\beta=2/3$. Apply Lemma~\ref{thirds} to the limiting scaled positions, with coincident points combined. The resulting moment has leading power $2l/3$ with nonzero coefficient, impossible for a polynomial. This concludes the proof.
\end{proof}
\section{Radiation}\label{radiation}

\begin{proof}[Proof of Corollary~\ref{silent}]
Pairing $I_L$ with any constant trace-free symmetric tensor gives the sum $\sum_i m_i H(z_i)$ for the corresponding harmonic form, and every homogeneous harmonic form arises in this way. By Theorem~\ref{finite} some component is not a polynomial in $t$ for a degree $l$ in the stated range. Its derivative of order $l+1$ is therefore not identically zero. It is real analytic, so its zeros are isolated. Since $\alpha_l>0$, the first two claims follow.

On the polygon, invariance under rotation by $2\pi/N$ leaves only azimuthal weights divisible by $N$. For degree $l<N$ this is weight zero, and a component of weight zero is constant under rigid rotation. The mass moment of degree $N$ has nonzero components of weight $\pm N$, which vary as $e^{\pm iN\omega t}$. This proves sharpness. For the upper bound through eight use Theorem~\ref{finite} through five and for equal masses, Theorem~\ref{reduce} below for six and seven unequal masses, and Theorem~\ref{eightbodies} for eight. The last two use no radiation argument.
\end{proof}
In the usual radiative multipole formula, assume the radiative moments start with the indicated Newtonian derivatives and have only higher-order corrections. In the first nonzero power coefficient each contributing channel then supplies its own squared leading amplitude. Distinct angular channels are orthogonal. Hence the first nonzero order occurs by $c^{-(2D(N)+1)}$ and by $c^{-(2N+1)}$ in the sharp classes above. This inference uses that flux formula and its source normalization. We do not derive this formula from the field equations of general relativity. The study \cite{EI} computes the outgoing wave of the rotating examples directly.

The use of nonpolynomiality is essential. Four equal masses at the vertices of a regular tetrahedron can fall towards their centre with distances proportional to $\tau^{2/3}$, where $\tau$ is the time left to collision. Their quadrupole vanishes. Their octupole is proportional to $\tau^2$, so it varies and is still silent. The multipole of degree four varies as $\tau^{8/3}$ and radiates.

\part*{II. Sharp cases and mass-ratio refinements}
The arguments through Theorem~\ref{reduce}, including the eight-point lemma, are analytic. The later elimination steps use exact arithmetic as indicated in the individual proofs.
\section{Unequal masses in bounded motion}\label{unequal}

\begin{theorem}\label{bounded}
Let the motion be defined without collision for all real time and bounded in the centre-of-mass frame. Then some harmonic moment of degree $2\le l\le N$ is not constant. If the masses are unequal and $N\ge6$ is even, one can take $l\le N-1$. The largest first varying degree over unequal lists and such motions is
\[
 2\ \text{ for }N=2,\qquad 4\ \text{ for }N=4,\qquad N-1\ \text{ for even }N\ge6,
\]
and it is $N-1$ or $N$ for odd $N$. The same holds over periodic motions.
\end{theorem}

\begin{proof}
\emph{Examples.} For $N=2$ every circular binary has a rotating quadrupole. For $N\ne4$, $N\ge3$, place one positive mass $M_0$ at the centre of a rotating regular polygon of $n=N-1$ equal masses $\mu\ne M_0$. The case $n=2$ means two antipodal bodies. With radius $\rho$ the angular speed is given by
\[
 \omega^2\rho^3=M_0+\frac{\mu}{4}\sum_{j=1}^{n-1}\csc(\pi j/n),
\]
and the force on the centre vanishes by symmetry. The central mass contributes nothing to the moments of positive degree. By Section~\ref{radiation} the first varying degree is $n=N-1$.

For $N=4$ use rhombus central configurations, a classical family \cite{Rh}. At phase zero put unit masses at $(\pm a,0,0)$ and masses $b$ at $(0,\pm1,0)$. Their squared angular speeds agree precisely when
\[
 \mathcal F(a,b)=\frac1{4a^3}-\frac b4+\frac{2(b-1)}{(1+a^2)^{3/2}}=0.
\]
Set $b=a^2$ to make the planar second moment isotropic. There is a root $1<a<2$, since $\mathcal F(1,1)=0$, the derivative along the curve at one is $\sqrt2-5/4>0$ and $\mathcal F(2,4)<0$. One such ratio is approximately $1.3201844$. The quadrupole is constant under rotation because the planar second moment is isotropic. Odd moments vanish by inversion. The moment of $(x_1+ix_2)^4$ has amplitude $2(a^4+b)>0$, so the first varying degree is four.

\smallskip
\noindent\emph{The bound $N$.} In the centre-of-mass frame a polynomial harmonic moment is constant by boundedness. Translation into this frame preserves polynomiality through any given degree. Constancy through degree $N$ forces zero velocity. To see this differentiate the projected powers of degrees $1,\ldots,N$ and use the Vandermonde matrix at distinct projections. A motion at rest contradicts the virial identity of Section~\ref{sec:moments}. This proves the first assertion and the values for $N=2$ and $N=4$.

Let $N=2h+2$ with $h\ge2$. Assume the harmonic moments through degree $N-1$ are constant. We will show that all masses are equal.

\smallskip
\noindent\emph{From harmonic to ordinary moments.}
At an instant of nonzero motion let $v_i=z_i'$. For generic null $\zeta$ put $y_i=\zeta\cdot z_i$. Differentiating the projected moments gives
\[
 \sum_i m_i(\zeta\cdot v_i)y_i^a=0,\qquad 0\le a\le N-2 .
\]
The $(N-1)\times N$ matrix of powers has rank $N-1$. Its kernel is generated by $(1/P'(y_i))_i$ for $P(X)=\prod_i(X-y_i)$, by comparing leading coefficients in Lagrange interpolation. Thus the products
\[
 m_i(\zeta\cdot v_i)\prod_{j\ne i}\zeta\cdot(z_i-z_j)
\]
are identical for all $i$. In particular every velocity is nonzero. The product identities hold for \emph{all} covectors. Indeed on the complex projective null conic each nonzero real linear factor has two conjugate zeros, namely the null lines in its real normal plane complexified. Factors from nonparallel real vectors have disjoint zero pairs, since their common perpendicular is a real line. Equality of the restricted products thus matches their real linear factors with multiplicity, and the constant ratio is one. Ordinary Vandermonde interpolation now gives the displayed sum for every generic real covector as well. At an instant of rest it holds trivially. By polarization every ordinary polynomial moment through degree $N-1$ is constant.

\smallskip
\noindent\emph{A planar restriction.}
Fix a moving instant and choose a generic linear projection to the plane. It keeps all points distinct, velocities nonzero, and preserves noncollinearity of every noncollinear triple. The product identities persist. If all points lie on a line in space, the second moment in the centre-of-mass frame keeps this line fixed for all time. The leftmost body then has strictly positive acceleration on the whole real line, impossible for a bounded convex function. Hence the projected points are noncollinear.

In the plane each point has the same multiset of directions when its velocity direction is added to the $N-1$ joining directions, by unique factorization. If $q$ points lie on a line of maximal occupancy, each parallel line containing a point has at least $q-1$ points. Thus $q\le h+1$. If $q=h+1$, the remaining $h+1$ points must all be on one parallel line, since $2h>h+1$. The square of the product of the two line equations has degree four and zero integral against the positive mass measure for all times. Hence every projected velocity is parallel to the lines. But the direction joining the leftmost point on one row to the rightmost on the other, with a common horizontal axis along the rows, occurs for just that pair. The other points lack that direction even with their velocities, a contradiction. Thus $q\le h$.

\smallskip
\noindent\emph{Forcing a conic.}
Let $E$ denote evaluation of plane polynomials of degree at most $h$ at the points. If it has rank $N$, choose $N$ polynomials giving an invertible square evaluation matrix $V$ with points as rows. For $M=\operatorname{diag}(m_i)$ and either diagonal coordinate matrix $X$, the matrices $V^\mathsf T M V$ and $V^\mathsf T M X V$ are constant by the ordinary moments through $2h+1$. The first remains invertible. Its inverse times the second has the coordinate values as eigenvalues, so each coordinate is constant by continuity. This is impossible.

We use the following elementary interpolation observation. At most $2d+1$ distinct planar points with at most $d+1$ on any line impose independent conditions on polynomials of degree at most $d$. To isolate one point, group the others by their lines through it. Pad the groups with singleton dummy groups to a total of $2d$. In a list with each group contiguous, pair positions $j$ and $j+d$. No pair belongs to one group. Join real pairs by lines, cover an unpaired real point by a line avoiding the target, and multiply the equations.

Any $N-1$ rows of $E$ are therefore independent. The unique row relation up to scale has all coefficients nonzero. If three or more points were on a line, testing with its equation times degree-$h-1$ polynomials would give a relation on at most $2h-1$ remaining points, impossible by the observation. With no three collinear, take a conic through any five. If a sixth were off it, pair the remaining $2h-4$ points and multiply the conic by their $h-2$ line equations. This isolates the sixth point, a contradiction. All points therefore lie on one nondegenerate conic, fixed in time by the constant moment of the square of its equation.

\smallskip
\noindent\emph{Determining the weights.}
Make a real affine change of planar coordinates. On a parabola $(u,u^2)$ the restricted moments include powers $u^j$ through $j=N$. Their derivatives force rest. On a hyperbola $(u,u^{-1})$ the weights $w_i=m_i u_i'/u_i$ annihilate all powers with $1\le |j|\le N-1$. The positive powers give $w_i=c/(u_i P'(u_i))$ for $P(X)=\prod(X-u_i)$. Applying the same formula to the reciprocals gives $w_i=c' u_i^{N-1}/P'(u_i)$. Thus nonzero motion requires all $u_i^N$ equal, impossible for $N>2$ distinct real numbers.

On the unit circle write $u_i=e^{i\theta_i}$ and $v(u)=(1,u,\ldots,u^{N-1})^\mathsf T$. The positive definite matrix $G=\sum_i m_i v(u_i)v(u_i)^*$ is constant since it uses only exponent differences. The square Vandermonde matrix gives $v(u_i)^*G^{-1}v(u_i)=1/m_i$. This trigonometric polynomial is constant on the arc swept out by a moving point, hence constant on the circle. All masses must agree. This proves the second assertion.
\end{proof}

\section{Six, seven and eight bodies}\label{seven}
The next argument uses a projection in which two of the points \emph{coincide}. In contrast, the rational interpolation in Lemma~\ref{thirds} used a generic projection.

\begin{lemma}\label{small}
In Lemma~\ref{thirds} one can replace $D(6)$ by $5$ and $D(7)$ by $7$.
\end{lemma}
\begin{proof}
Combine repeated points and discard the origin. The preceding five-point argument handles all lists of length at most five. Suppose the required vanishing holds for $n=6$ or $7$ distinct nonzero points $b_i$. The second moment is $cI$, $c>0$, and the fourth moment polynomial is $|x|^2 x^{\mathsf T}Ax$ with $A>0$. The proof with $W_0$ above gives
\begin{equation}\label{rank6}
 \operatorname{span}\{b_i b_i^{\mathsf T}\}=\operatorname{Sym}_3 .
\end{equation}
In particular the points cannot lie in the union of two planes through the origin, since the product of their equations is a nonzero quadratic. The weighted mean is zero, so the affine span is three-dimensional.

\smallskip\noindent\emph{Projecting along a chord.}
Choose any unoriented direction determined by a pair. Write coordinates in an orthonormal frame as $(\Re y,\Im y,h)$ with $h$ along this direction. Combine the equal projections into $r$ distinct nodes $y_j$, with masses $M_j$ and mean heights $H_j$. Thus $r\le n-1$. Since $y^q$ and $h y^{q-1}$ are harmonic, the two columns
\[
 (M_j y_j)_j,\qquad (M_j H_j)_j
\]
belong to the kernel of the evaluation matrix with rows $(y_j^a)_j$ for $a=0,1,3,4$, and also $a=6$ when $n=7$. If the kernel is one-dimensional, all $H_j$ vanish. Indeed $H_j$ are real and the projections span the plane.

In fact $r\ge4$. Fewer than three nodes cannot span the plane with zero mean. With three, write $s_q=\sum M_jy_j^q$. Then $s_3\ne0$ by Vandermonde and $s_1=s_2=0$. The cubic recurrence and $s_4=s_5=0$ give $e_1=e_2=0$ for the elementary symmetric functions of the three nodes. Thus all $y_j^3$ are the same nonzero number and all $|y_j|=\rho$. The harmonic quintic $y^3(8h^2-|y|^2)$ gives weighted mean height square $\rho^2/8$, whereas the isotropic second moment gives $\rho^2/2$.

At four nodes the first four rows have rank at least three, since at most one independent polynomial of degree at most four can vanish there. At five nodes their rank is four. Thus for $r=4,5$ every mean height is zero. In particular, if only one projected group has more than one point, the points lie in the union of the horizontal plane and a plane through the origin containing that vertical line, contrary to \eqref{rank6}.

\smallskip\noindent\emph{Six points.}
A collinear triple would give $r\le4$, hence precisely one triple and three singletons, already excluded. Every direction must occur for at least two pairs, since a single pair would give $r=5$. Thus there are at most seven directions. Pach, Pinchasi and Sharir \cite[Theorem~1.1]{PPS} give at least nine for six noncoplanar points with no three collinear. This proves the six-point assertion.

\smallskip\noindent\emph{Seven points.}
Call a direction simple if it occurs for just one pair. It gives six nodes. The five rows must have rank below five, since otherwise all mean heights vanish and \eqref{rank6} fails. A row relation is a multiple of the monic degree-six polynomial of the nodes. The missing fifth power gives $\sum_{j=1}^6 y_j=0$. Consequently \emph{every simple line passes through the same point}
\[
 S=\sum_{i=1}^7 b_i .
\]
Indeed the projection of this unweighted sum equals the repeated node.

A direction with two pairs and three singletons gives a reflection of the point set. The two horizontal offsets of the paired lines are independent, since otherwise both lines lie in a single plane through the origin and the other points are horizontal. With $x$ horizontal and $z$ vertical, the coefficient of $z$ in $\sum_i\mu_i(x\cdot b_{i,\perp}+zh_i)^4$ vanishes by the mean heights. Divisibility by $|x|^2+z^2$ then forces the coefficient of $z^3$ to vanish. Independence gives zero weighted third height moment on each paired line. The first and third moments on a two-point line force opposite heights and equal masses. Reflection in the horizontal plane therefore swaps each pair and fixes the three singletons. In particular this direction is perpendicular to $S$.

There are no collinear triples. Otherwise projecting along such a triple gives $r=4$ or $5$. The single nonsingleton case is impossible, leaving only multiplicities $3,2,1,1$. The triple and the parallel pair span an affine plane with five points. Both singletons must be outside it. Indeed, if just one point lay outside a plane of six, all six joining lines from that point would be simple and would force $S$ to be that point. The other six would sum to zero, so their plane would contain the origin. This contradicts \eqref{rank6} since the extra point adds at most one to the three-dimensional span of the planar squares.

For a plane of five, a line from either outsider to a member of the triple is transverse to the plane. A transverse triple would have to use both outsiders and could have no second parallel pair, already excluded. A nonsimple transverse direction must therefore consist of two pairs and three fixed points. Reflection would fix the three remaining planar points on the intersection of the two planes, a line. The reflection plane is distinct since two planar points are moved. The only triple in the plane of five is the original one, and one of it has moved. This is impossible. Thus the three lines from each outsider to the triple are simple, forcing $S$ to equal both outsiders.

Now let $s,d,t$ count directions with one, two and three pairs. The same directions theorem gives $s+d+t\ge12$, while $s+2d+3t=21$. Hence $s\ge3+t$. If $S$ is not a vertex, simple pairs are disjoint. Then $s=3$, $t=0$ and the graph of double-direction pairs is connected, being the complete graph minus three disjoint edges. Since all those edges are perpendicular to $S$, full affine span forces $S=0$. The three simple pairs lie on three lines through zero, contradicting \eqref{rank6} even with the seventh point.

If $S$ is a vertex, the other six points sum to zero. Their mutual edges can only be double or triple since no three points are collinear. At most $s-3\le3$ triple directions occur. Sort these six points by the value of $S\cdot b_i$. Each vertex is joined to at most three vertices of different value, since only triple directions can do this and each is a matching. Thus either all values agree or there are two classes of three. In the latter case the nine edges between the two parallel planes require three perfect matchings, each of parallel segments. Each matching translates one triple onto the other since the normal displacement is fixed. Two distinct such translations are impossible for a finite set. In the former case the common value is zero by summation. The six points in $S^\perp$ again contradict \eqref{rank6}. Here $S\ne0$ because the origin was discarded.
\end{proof}

\subsection*{Eight points}
\begin{lemma}\label{eight}
Let eight distinct nonzero vectors with positive weights have weighted sum zero. Some harmonic moment of degree $2$, $4$, $5$, $7$ or $8$ is nonzero.
\end{lemma}
\begin{proof}
Suppose they all vanish. The argument for \eqref{rank6} uses degrees two and four only, so it applies, and the points do not lie in the union of two planes through the origin. Project along a direction $u$ determined by a pair, with the notation above. Now $r\le7$ and the evaluation matrix has the six rows $a=0,1,3,4,6,7$. Let $E$ be the span of the polynomials $y^a$ with these $a$. So $E$ consists of the polynomials of degree at most seven without terms $y^2$ and $y^5$. The rank of the matrix is six minus the dimension of the space $E_0\subset E$ of polynomials vanishing at all nodes. Its kernel contains the two columns $(M_jy_j)$ and $(M_jH_j)$. The first is nonzero, so the rank is at most $r-1$ and $\dim E_0\ge7-r$. If the kernel is one-dimensional, all $H_j$ vanish, as before. Let $e_k$ be the elementary symmetric functions of the nodes, $P$ their monic polynomial, and $\omega$ a primitive cube root of unity.

\smallskip\noindent\emph{At most five nodes.}
For $r\le2$ the nodes cannot span the plane with zero mean. For $r=3,4,5$ the multiples of $P$ of degree at most seven have dimension $8-r$. The coefficient of $y^5$ is a nonzero linear form on them, so $\dim E_0=7-r$ exactly, the kernel is one-dimensional, and the forms giving the coefficients of $y^5$ and $y^2$ are proportional.

Let $r=5$. On $(c_2y^2+c_1y+c_0)P$ these forms are $c_2e_2-c_1e_1+c_0$ and $-c_2e_5+c_1e_4-c_0e_3$. So $e_4=e_1e_3$, $e_5=e_2e_3$ and
\[
 P=(y^3-e_3)(y^2-e_1y+e_2).
\]
Here $e_3\ne0$, since the nodes are distinct. Three nodes form an orbit $\{\omega^ky_1\}$. The vector equal to $\omega^k$ on this orbit and zero at the other two nodes is in the kernel, so it spans the kernel. Hence $M_jy_j=0$ at two distinct nodes, which is impossible.

Let $r=4$. The forms on $(c_3y^3+c_2y^2+c_1y+c_0)P$ are $c_3e_2-c_2e_1+c_1$ and $c_2e_4-c_1e_3+c_0e_2$. So $e_2=0$, $e_4=e_1e_3$ and $P=(y^3-e_3)(y-e_1)$. As before the kernel is carried by an orbit $\{\omega^ky_1\}$. So the fourth node is zero, and the masses on the orbit have a common value $M$. Put $\rho=|y_1|$ and let $V_j$ be the second height moment at node $j$. All $H_j$ vanish. The harmonics $y^q((q+1)h^2-|y|^2/2)$ with $q=2,3$ show that the three $V_j$ on the orbit are equal and then that $V_j=M\rho^2/8$. The isotropic second moment gives $V_0=9M\rho^2/8$ at the node zero. So each of the four nodes carries at least two points, hence exactly two. A pair at heights $p$ and $-p'$ with mean height zero has moments
\[
 V=Mpp',\quad t=Mpp'(p-p'),\quad U=Mpp'(p^2-pp'+p'^2),\quad v=Mpp'(p-p')(p^2+p'^2)
\]
of orders two to five. The harmonic $y(h^3-\frac34h|y|^2)$ shows that $t$ has one value on the three nodes of the orbit. So the pairs there are equal. The harmonics $y^3(80h^4-60h^2|y|^2+3|y|^4)$ and $y^3(h^5-\frac54h^3|y|^2+\frac3{16}h|y|^4)$ of degrees seven and eight give $80U-60V\rho^2+3M\rho^4=0$ and $v=\frac54\rho^2t$. With $pp'=\rho^2/8$ the first says $(p-p')^2=\frac{13}{40}\rho^2$. In particular $p\ne p'$, and the second gives $p^2+p'^2=\frac54\rho^2$, that is, $(p-p')^2=\rho^2$. This is a contradiction.

Let $r=3$. The vector $(M_jy_j)$ is annihilated by the rows $0,1,3,4$. The generalized Vandermonde determinants with exponents $0,1,3$ and $0,1,4$ give $e_1=0$ and $e_1^2-e_2=0$. So the nodes form an orbit, and the kernel gives equal masses. The harmonic $y^3(8h^2-|y|^2)$ gives $\sum V_j=3M\rho^2/8$, against $3M\rho^2/2$ from the isotropic second moment.

\smallskip\noindent\emph{Six nodes.}
The coefficients of $y^5$ and $y^2$ in $(c_1y+c_0)P$ are $c_1e_2-c_0e_1$ and $c_0e_4-c_1e_5$. If one of these forms is nonzero, the kernel is one-dimensional and every $H_j$ vanishes. Otherwise $P=y^6-e_3y^3+e_6$ with $e_6\ne0$, and the nodes form two orbits under $\omega$ with different cubes. The rows with $a\equiv0$ and $a\equiv1\pmod3$ show that a kernel vector is a multiple of $\omega^k$ on each orbit. Since $M_jH_j$ is real, it vanishes. So every $H_j$ vanishes here too.

If only one node carries more than one point, the other points lie in $u^\perp$ and this group lies in a plane through $0$ and $u$, which contradicts \eqref{rank6}. So there are exactly two pairs and four single points. Write $a_1,a_2$ for the horizontal offsets of the two pairs. They are independent, since otherwise both paired lines lie in one plane through zero and the singletons in another. In the quartic moment polynomial $Q(X,z)=(|X|^2+z^2)A(X,z)$, with $X$ horizontal and $A$ quadratic, the coefficient of $z$ vanishes by the mean heights. Thus the mixed part of $A$ vanishes, so the coefficient of $z^3$ is also zero. This says $t_1a_1+t_2a_2=0$ for the weighted third moments. Hence both are zero. On each pair $V>0$ and $t=V(p-p')$, so $p=p'$ and the zero mean gives equal weights. Reflection in $u^\perp$ swaps the two points of each pair, which have equal weights, and fixes the single points.

\smallskip\noindent\emph{Simple directions.}
A collinear triple would give at most six nodes and cannot occur in the only surviving six-node pattern. Thus a direction is either represented by one pair or by two disjoint pairs. In the second case its reflection moves exactly four points. Call a direction simple if it occurs for just one pair. Then $r=7$. Only multiples of $P$ vanish at the nodes in degree seven. If $P\notin E$, the kernel is one-dimensional, all $H_j$ vanish and \eqref{rank6} fails as above. So $P\in E$ and in particular $e_2=0$. Let $b_i-b_j$ be the pair, $\zeta=\zeta(s)$ the null vector with $\zeta\cdot b=y$, $S=\sum_kb_k$ and $C=SS^T-\sum_kb_kb_k^T$. The nodes are the eight projections with one copy of $\zeta\cdot b_i$ removed. So $2e_2=\varphi_i(\zeta)$, where
\[
 \varphi_i(\zeta)=\zeta^TC\zeta-2(\zeta\cdot S)(\zeta\cdot b_i)+2(\zeta\cdot b_i)^2 .
\]
In this identity $\zeta$ may have any nonzero complex scale, since the zero condition is homogeneous. For real $u$ the null vectors orthogonal to $u$ are two conjugate lines, and different directions $u$ have different pairs. On the null conic $\varphi_i$ is a polynomial of degree at most four in $s$, with $s=\infty$ allowed as a zero. So either $\varphi_i$ vanishes identically there, or $b_i$ lies on at most two simple pairs. In the first case the symmetric matrix of $\varphi_i$ is a multiple of $I$. Put $c_i=b_i-S/2$. Then $c_ic_i^T$ equals a fixed matrix plus a multiple of $I$. For two such points $c_ic_i^T-c_k c_k^T$ is a multiple of $I$ of rank at most two, hence zero, and $c_k=-c_i$. So there are at most two such points.

\smallskip\noindent\emph{Reflections.}
At least six points each have at most two simple partners. Fix any one of these points. At least five of its seven incident chords therefore have a second parallel pair. Each of these chords gives a reflection carrying the chosen point directly to its partner. The five mirrors are distinct because a reflection has only one image of that point. Let $W$ be the group generated by all these reflections. Its permutation action on the eight points is faithful, since a linear map fixing a spanning set is the identity. Thus $W$ is finite. Each of the six points has an orbit of size at least six, so they lie in a single orbit $\mathcal O$ with $6\le|\mathcal O|\le8$, and at most two points remain.

Write $q=|\mathcal O|$. The weights on $\mathcal O$ are equal. We finish without classifying finite reflection groups.

If $q=8$, choose the projection axis parallel to none of the eight vectors. The complex coordinates $y_i$ are all nonzero. Their power sums $p_j$ vanish for $j=1,2,4,5,7,8$ by centring and harmonicity. Newton's identities
\[
 k e_k=\sum_{j=1}^k(-1)^{j-1}e_{k-j}p_j,\qquad e_0=1,
\]
give $e_k=0$ for $1\le k\le8$ with $3\nmid k$. Indeed each summand either has $3\nmid j$ and vanishing $p_j$, or has $3\mid j$ and vanishing $e_{k-j}$ by induction. This contradicts $e_8=\prod_i y_i\ne0$.

Suppose $q=6$ or $7$. The complement is invariant. If it consists of two independent vectors $v,w$, at most one plane reflection fixes both, namely reflection in their span. At most one exchanges them, since its normal must be parallel to $v-w$. Each of the five partners must be reached by a single generating reflection, so these two possible mirrors do not suffice. Thus the complement spans an invariant line, which we take as the vertical axis. Every generating reflection either fixes this axis pointwise or is reflection in the horizontal plane. All points in $\mathcal O$ therefore have the same absolute height. Height zero would put the set in two planes through the origin, contrary to \eqref{rank6}. A horizontal generating mirror would then move every point of $\mathcal O$, hence at least six points. Each generator moves exactly four. Thus every generator fixes the vertical coordinate.

It follows that the orbit lies at a single nonzero height $z$. No orbit point lies on the axis, since it would then be fixed. Project along the axis. The complementary points contribute zero to every positive power of $y$. On $\mathcal O$ the power sums of degrees $1,2,4,5,7$ vanish as before. The harmonic polynomials $hy^3$ and $hy^6$ supply the missing degrees $3,6$ after division by $z$. Thus all power sums through $q$ vanish, contradicting $e_q=\prod_{\mathcal O} y_i\ne0$.
\end{proof}

\begin{theorem}\label{eightbodies}
For $N=8$ one can replace $D(8)=10$ by $8$ in Theorem~\ref{finite}. The degree eight is attained by eight equal masses on a rotating regular octagon.
\end{theorem}
\begin{proof}
In the proof of Theorem~\ref{finite} the cutoff $D(N)$ enters in three places. The algebraicity step needs the degrees through $N$. At infinity there are at most eight distinct scaled points after coincident points are combined. Lemma~\ref{eight} applies if there are eight nonzero ones. Otherwise Lemma~\ref{thirds} applies with $D(k)\le D(7)=8$. At a finite collision let $k$ be the smallest nonsingleton group size and $h$ the number of \emph{all} nonsingleton groups, including any larger than $k$. Thus $hk\le8$. For example, sizes $2,3,3$ give three interpolation nodes although only one group is smallest. The same two lemmas bound the degree $J$ there by $8$ if $h=1$, and by $D(k)=k\le4$ if $h\ge2$. The Hermite interpolation needs degree $h(J-1)+1$, which is at most $8$ for $h=1$ and at most $hk-h+1\le7$ for $h\ge2$. The rest of the proof is unchanged. Section~\ref{radiation} gives the octagon.
\end{proof}
Lemma~\ref{eight} does not assume that the configuration is central. It uses degree eight, so it does not decide whether \eqref{assertion} holds for all unequal lists of eight masses. Omitting degree eight removes the row $a=7$. At a simple direction the remaining rows $a=0,1,3,4,6$ are independent on seven distinct nodes, since a polynomial of degree at most six vanishing there is zero. The kernel therefore has dimension two for every such projection. The two kernel vectors alone impose no further rank restriction.

\section{Reduction to central configurations}\label{sec:reduce}

Recall the target degree $d(k)$ from \eqref{target}. A centred configuration is called central here if its Newtonian acceleration at each point is $-\kappa b_i$ with a common $\kappa>0$. The following gives an explicit necessary condition for any violation of the proposed threshold.

\begin{theorem}\label{reduce}
Suppose a positive mass list, with at least two different masses, has a collision-free Newtonian arc on which every harmonic moment through degree $d(N)$ is polynomial. Then there exists a real, three-dimensional, positive-mass central configuration of some size $8\le k\le N$ with
\begin{equation}\label{filter}
 \sum_i\mu_i H_l(b_i)=0\qquad
 (1\le l\le d(k),\quad 3\nmid l)
\end{equation}
for every homogeneous harmonic $H_l$. In particular \eqref{assertion} holds for all unequal lists with $N\le7$, and the degree five at $N=6$ is attained. For $8\le N\le15$ a configuration forced by the proof has vanishing through the possibly higher cutoff $d(N)$ in \eqref{filter}.
\end{theorem}
\begin{proof}
Work in the centre-of-mass frame. For odd $N$ and $N\le4$ the algebraicity step of Theorem~\ref{finite} applies directly. For even $N\ge6$ we need one fewer moment.

\smallskip\noindent\emph{Finite fibres away from a line.}
For fixed unequal masses the map recording the harmonic moments through $N-1$ has finite fibres on the real distinct noncollinear configurations. Indeed each fibre is semialgebraic. An infinite one contains a nonconstant smooth arc by semialgebraic cell decomposition \cite{Coste}. The part of the proof of Theorem~\ref{bounded} beginning with differentiation of the projected moments applies to that arc verbatim. The only use there of the complete Newtonian equations after differentiation was to discard the collinear case, already excluded here. A moving arc would force equal masses.

When these moments are prescribed polynomials in time, adjoin $t$ as a variable and project the semialgebraic incidence set to $(t,z_{i,a})$ for any coordinate. The projection is semialgebraic by Tarski--Seidenberg and has empty interior by finite fibres. Hence a nonzero polynomial vanishes on it. Indeed in a finite sign decomposition each nonempty piece must have a nontrivial equality. Multiply one such polynomial from each piece. On any noncollinear open subarc each coordinate is therefore algebraic, and the relations continue by real analyticity.

No finite endpoint can have unbounded positions. Otherwise normalize by the largest radius and pass to a limiting configuration of maximum radius one. Its harmonic moments through $N-1$ vanish by homogeneity. If there are fewer than $N$ distinct nonzero points, project generically and use the first $b$ powers for $b$ nonzero projected nodes, which contradicts the Vandermonde determinant and positivity. If there are $N$, project along a chord, giving at most $N-1$ nodes. A noncollinear limit leaves a nonzero projection. A collinear limit already has nonzero trace-free second moment. This proves boundedness without an integrality assumption.

\smallskip\noindent\emph{The collinear alternative.}
If the motion stays collinear, let $I=\sum m_i|z_i|^2$ and $n$ be a unit vector along the line. The trace-free second moment is $I(nn^{\mathsf T}-\mathrm{Id}/3)$. Traces of its square and cube make $I^2$ and $I^3$ polynomial and thus $I$ polynomial by cancellation in $\mathbb R[t]$. By $I''=4E+2U$, the positive potential $U$ is polynomial. Positions and speeds stay bounded near finite ends and the pair distances stay positive there, so the solution is complete.

Write $z_i=s_i n$ in increasing order, choosing the orientation continuously. The conserved angular momentum has magnitude $J=I|n'|$. If $I$ is constant the second moment fixes the line, and the leftmost coordinate is a bounded strictly convex function on $\mathbb R$, impossible. Otherwise $I\to\infty$ at $+\infty$. The positive weighted width $W=\sum_{i<j}m_i m_j(s_j-s_i)$ satisfies
\[
 W''=\frac{J^2}{I^2}W-
 \sum_{i<j}\frac{m_i m_j(c_j-c_i)}{(s_j-s_i)^2},
 \qquad c_i=\sum_{a<i}m_a-\sum_{a>i}m_a .
\]
Indeed $W=\sum m_ic_i s_i$ and projection of acceleration onto the line adds the centrifugal term. The first term tends to zero since $W=O(\sqrt I)$. The sum is bounded below by a positive constant times $U^2$ by Cauchy--Schwarz and strict increase of $c_i$. A positive polynomial $U$ is bounded away from zero for large time, giving $W''\le -c<0$, a contradiction.

\smallskip\noindent\emph{Where a counterexample must occur.}
We now have the algebraicity and endpoint bounds needed in Section~\ref{sec:moments}. At a finite collision the scale argument gives distinct leading points in each colliding group. Multiplying the accelerations by $\tau^{4/3}$ shows that these points form a central configuration with $\kappa=2/9$. At infinity use the maximal scale argument there, combining coincident scaled points into their total masses and using the group barycentre equations. The resulting distinct points likewise have $\kappa=2/9$. A nonzero moment of degree $l\le d(N)$ with $3\nmid l$ at this latter limit immediately contradicts polynomiality because its leading growth exponent is $2l/3$.

At a finite endpoint take a smallest colliding group of size $k$. If it has such a nonzero moment through $d(k)$, the first fractional internal exponent $e$ in Section~\ref{sec:moments} has $\lfloor3e/2\rfloor\le d(k)$. The same barycentre argument and Hermite interpolation give a contradiction. For one group use monotonicity, and for $h\ge2$ groups the degree cost is at most $h(k-1)+1\le N-1$. Thus at least one limiting configuration satisfies \eqref{filter}. Its vanishing trace-free second moment forces full span. Lemmas~\ref{thirds} and~\ref{small} exclude every size through seven. With $N\le15$, two colliding groups would leave a smallest group of size at most seven. For just one group the interpolation works through $d(N)$ itself. This proves the strengthened cutoff. For $N=6$ the centred pentagon of Theorem~\ref{bounded} attains degree five.
\end{proof}

This reduction identifies a concrete gap in the unrestricted problem. For example eight bodies require testing just the degrees $1,2,4,5,7$ on an eight-point central configuration. Conversely, any configuration satisfying \eqref{filter} gives a homothetic Newtonian motion with polynomial harmonic moments through $d(k)$ after rescaling to $\kappa=2/9$ and taking $z_i=t^{2/3} b_i$ for $t>0$. The converse does not ensure an unequal mass list.

\begin{corollary}\label{planar}
Assertion \eqref{assertion} holds for unequal lists on the following classes without a boundedness assumption.
\begin{enumerate}
\item arcs in a fixed plane in the centre-of-mass frame,
\item arcs admitting collision-free continuation to an infinite time end with nonzero centre-of-mass energy,
\item arcs admitting continuation to a finite collision with a colliding group of at most seven members.
\end{enumerate}
For even $N\ge6$ the degree $N-1$ is attained in the first two classes.
\end{corollary}
\begin{proof}
For the first class the limiting points at either type of end still lie in the plane, contradicting full span. In the second class run the infinity argument, reversing time if needed. All distances tend to infinity and all velocities tend to zero by $\beta=2/3$ and differentiated Puiseux expansions in the centre-of-mass frame. This would give zero energy. In the third class use the smallest colliding group at that end. For the first two classes the rotating examples are planar, complete and have strictly negative energy by the virial identity. For at most five bodies the assertion is Theorem~\ref{finite}.
\end{proof}

\section{Small mass contrast and one exceptional mass}\label{sec:contrast}

The reduction has consequences for unbounded, nonplanar solutions with no hypothesis on the end of the orbit.

\begin{theorem}\label{contrast}
Fix $N\ge 5$. Assertion \eqref{assertion} holds on every collision-free arc for each of the following classes.
\begin{enumerate}
\item Positive unequal masses with $\max m_i/\min m_i<1+\epsilon_N$, for some $\epsilon_N>0$.
\item One exceptional positive mass and $N-1$ equal masses of a different value, provided $N\not\equiv4\pmod6$ or $N=10$.
\end{enumerate}
For even $N\ge6$ the degree $N-1$ is attained for every list in the second class, and for lists in the first class with arbitrarily small contrast. For one exceptional mass and $N\equiv4\pmod6$, $N\ge16$, some harmonic moment of degree at most $N$ is not polynomial. Polynomial moments through degree $N-1$ require a configuration consisting of the exceptional axial point and $(N-1)/3$ equilateral triples around its axis, with distinct projected cubes.
\end{theorem}

The key is to use the exceptional body to choose a projection. All remaining nonzero projections then have equal individual weights, even if their multiplicities differ. We first prove the required configuration statements.

\begin{lemma}\label{axisfilter}
Let $n\ge8$ distinct real points with all but possibly one weight equal satisfy the vanishing in \eqref{filter} through degree $n-1$. Then $n\not\equiv0\pmod3$. If $n\equiv1\pmod3$, the points have the triple structure in Theorem~\ref{contrast}, and vanishing through degree $n$ is impossible. If $n\equiv2\pmod3$ and the configuration is central, all weights are equal. No equal-weight configuration satisfies the stated vanishing.
\end{lemma}

\begin{proof}
\emph{Projected triples.}
Normalize the common weight to one. If the distinguished point is zero, project generically. Newton's identities through $n-1$ for the remaining points show that the polynomial $\prod(1-y_i t)$ involves only $t^3$, since its formal logarithm does through its full degree. This is impossible, as the nonzero projections would occur in triples $y,\omega y,\omega^2y$ for generic projection. For real nonzero vectors no fixed pair can project in this ratio identically on the null conic, and there are only finitely many pairs.

Take the vertical axis through the distinguished nonzero point and the origin. Write $y=x_1+ix_2$, $h=x_3$. The same identities now apply to all off-axis points. There are $3m>0$ of them in projected triples, with $s$ distinct nonzero cubes $z_j=y^3$. Each of the three projected nodes at cube $z_j$ occurs $p_j$ times, $\sum p_j=m$. Write $\rho_j=|z_j|^{1/3}$. Let $b=n-3m$ be the number on the axis. All points on one projected vertical line are counted with their own heights.

\smallskip\noindent\emph{A bound on the axial population.}
For an integer $q\ge0$ the polynomials
\[
 h y^q,\qquad y^q\big((q+1)h^2-|y|^2/2\big)
\]
are harmonic. For $q=3a$ with $a\ge1$ the second identity gives
\[
 \sum_{j=1}^s z_j^a\big((3a+1)V_j-3p_j\rho_j^2/2\big)=0,
 \qquad 3a+2\le n-1 ,
\]
where $V_j$ sums the squared heights at the cube. The first polynomial with $q=3a$ shows that the total height at each cube is zero if $s$ rows are available. With $q=3a+1$ for $0\le a<m$ the first polynomial shows that the three line sums of heights at a fixed cube are equal. Indeed the matrix in $z_j$ is Vandermonde and the three real sums satisfy the relation with coefficients $1,\omega,\omega^2$. The indicated rows are available even when $b=1$.

If $b\ge3$, the first test at $q=3a$ has $m$ rows for $1\le a\le m$. Therefore every line has mean height zero. In particular $V_j=0$ for $p_j=1$. In the squared-height test the number of columns is at most
\[
 B=s+\#\{j:p_j\ge2\}\le m .
\]
The first $B$ rows are independent on these columns. They are evaluation and Euler derivative at nonzero nodes on the span of $X,\ldots,X^B$. A polynomial killed by these conditions has the prescribed $B$ zeros counted with multiplicity as well as the zero at the origin. Thus all coefficients must vanish, impossible since the slope $3V_j$ and constant $V_j-3p_j\rho_j^2/2$ cannot both vanish. This proves $b\le2$.

For $b=1$, if $s<m$ the first test has $s$ rows and forces zero total off-axis height. This contradicts the weighted first moment on the axis. Thus $s=m$ and each triple is at one common height. With the additional degree $n=3m+1$ the same contradiction follows even when $s=m$.

\smallskip\noindent\emph{Two axial points.}
For $b=2$ all line means are zero by the $m$ first-moment rows. The squared-height test has $m-1$ rows. Hence $B=m$, so every $p_j$ is one or two. Every off-axis line consists of a point at zero height or of two opposite heights. In the latter case the absolute heights on the three lines at one cube agree. Indeed apply the second harmonic test with $q=3a+2$, $0\le a<m$. The radial parts cancel and the same Vandermonde argument equates the three squared-height sums. Thus the off-axis configuration is invariant under both horizontal reflection and rotation by $2\pi/3$.

The axial points have heights $A,-B_0$ with $A,B_0>0$ and weights $M_+,M_-$ satisfying $M_+A=M_-B_0$. In a central configuration their joint field at the off-axis points must respect horizontal reflection, since the remaining field and the required acceleration do. At an equatorial point its vertical component immediately gives $A=B_0$. Otherwise take an off-axis pair at heights $\pm h$, $h>0$, radius $\rho$. Set
\[
 f_\pm(x)=(\rho^2+(h\mp x)^2)^{-3/2},\qquad
 S=f_++f_-,\quad D=f_+-f_- .
\]
Equality of the two horizontal accelerations gives $M_+D(A)=M_-D(B_0)$. The sum of the two vertical accelerations is zero. Cancelling its terms in $h$ by the horizontal equation gives $M_+A S(A)=M_- B_0 S(B_0)$. Thus $S$ and $D(x)/x$ have the same values $S_0,C$ at both heights, with $C>0$. At either $x$,
\[
 \frac{((S_0-Cx)/2)^{-2/3}-((S_0+Cx)/2)^{-2/3}}{x}=4h.
\]
The left side is strictly increasing on $0<x<S_0/C$ by its binomial series in $x^2$ with positive coefficients. Hence $A=B_0$ and the masses agree.

\smallskip\noindent\emph{Excluding the equal-weight limit.}
Here centrality is unnecessary. Every nonzero point can be distinguished. There is no origin among the points, since taking it as distinguished was excluded. The preceding argument through the rotation assertion gives a rotation of order three about every occupied axis. When $b=1$ there is only one point per axis, and when $b=2$ the two are antipodal with equal radii by the first moment. The number of axes is at least six by \eqref{rank6}.

For completeness count the finite rotation group $G$ preserving the point set. It is finite since the points span space. The points on the unit sphere with nontrivial stabilizer form finitely many orbits with cyclic stabilizer orders $r_i\ge2$. Counting the two fixed poles of every nonidentity rotation gives
\[
 \sum_i(1-1/r_i)=2-2/|G|.
\]
Two orbits would both have stabilizer order $|G|$, hence just one axis. One orbit is impossible. With three, sorting the orders gives $(2,2,r)$, $(2,3,3)$, $(2,3,4)$ or $(2,3,5)$ by $\sum 1/r_i>1$. The first three have at most one, four and four axes respectively with stabilizer divisible by three, by orbit sizes. In the last case $|G|=60$ and the twenty order-three poles form a single orbit. Consequently $b=2$ and the full point set consists of these twenty poles at one radius.

Normalize the radius to one. For distinct unoriented order-three axes with unit representatives $v,w$, compose rotations of $120^\circ$ about $v$ and $\pm w$. The two absolute half-angle cosines are $|1\mp3v\cdot w|/4$ by multiplication of unit quaternions. The only possible orders are two, three and five. Thus both numbers belong to $\{0,1/2,(\sqrt5-1)/4,(\sqrt5+1)/4\}$, forcing $|v\cdot w|=1/3$ or $\sqrt5/3$. The isotropic second moment gives six of the former and three of the latter among the nine other axes. For the Legendre polynomial normalized at one,
\[
 1+6P_{10}(1/3)+3P_{10}(\sqrt5/3)=61750/19683\ne0.
\]
This contradicts vanishing of the degree-ten zonal harmonic about $v$. The lemma follows.
\end{proof}

\subsection*{The exceptional triangle arrangement}\label{triangles}

We now exclude the arrangement for ten points. The same calculation restricts every larger instance. Write $A\ne0$ for the axial height, $c>0$ for its weight, and $h_i$ for the height of the triangle with projected cube $z_i$ and radius $\rho_i$. Put $S=\sum_i h_i=-cA/3$. Let $P(Z)=\prod_i(Z-z_i)$ and $L_i$ be the Lagrange basis at the cubes. All sums in the next two displays are over triangles. The harmonics of vertical degrees one and two used above give, for every polynomial $p$ of degree below $m$,
\begin{align*}
 \sum h_i p(z_i)&=S p(0),\\
 \sum\big[(h_i^2-\rho_i^2/2)p(z_i)+3h_i^2 z_i p'(z_i)\big]&=AS p(0).
\end{align*}
Here the test $p=1$ includes the axial contribution. In particular
\begin{equation}\label{height}
 h_i=S L_i(0)\ne0,\qquad
 \rho_i^2/2=(4+6\lambda_i)h_i^2-(3S+A)h_i,\qquad
 \lambda_i=\sum_{j\ne i}\frac{z_i}{z_i-z_j}.
\end{equation}
To check the second identity, use $p=L_i$ and
$z_j L_i'(z_j)=z_i h_i/((z_j-z_i)h_j)$ for $j\ne i$. The regular part at $Z=z_i$ of
\[
 \sum_j\frac{h_j}{Z-z_j}=\frac{S}{Z}\left(1-\frac{P(0)}{P(Z)}\right)
\]
gives $\sum_{j\ne i}z_i h_j/(z_i-z_j)=S-h_i-h_i\lambda_i$. These substitutions yield \eqref{height}.

Consequently the real skew matrix $K$ with zero diagonal and entries
$K_{ij}=\Im(z_i/(z_i-z_j))$ off the diagonal kills both $\mathbf1$ and $h$. The first assertion follows since $\lambda_i$ is real, the second from the regular part just calculated. These two vectors are independent. Indeed if all heights were $H$, the first identity would give a regular $m$-gon of cubes by Newton's identities. Their common radius would obey $\rho^2=2H^2(1+d)$ with $d=-A/H=3m/c>0$ by the quadratic moment. The zonal tests of degrees four and five, divided by $3mH^l$ in degree $l$, would then give
\[
 (d+1)(2d^2+d-7)/2=0,\qquad
 -(d+1)(d-3)(2d^2+4d-1)/2=0.
\]
The two polynomials after removal of the common factor and scalar have resultant $-252$. In fact equal radii are also impossible. On writing $u_i=z_i/|z_i|$ in that case, the weights annihilate $u_i^a$ for $1\le |a|<m$ by reality. The two Vandermonde kernels for the positive and negative powers give $h_i=C/(u_i P_u'(u_i))=C' u_i^{m-1}/P_u'(u_i)$ for $P_u=\prod(Z-u_i)$. This forces a regular polygon and equal heights.

\smallskip\noindent\emph{Three triangles.}
For $m=3$ a nonzero real skew matrix has rank two, so $K=0$. The cubes are therefore on a single real line through zero in the complex plane. Rotate about the axis and scale so that their real cube roots are $u=(1,x,y)$ with nonzero, distinct entries. These are signed radii. Put $(p,q,r)=(1,x^3,y^3)$ and
\[
 v=(qr(q-r),rp(r-p),pq(p-q)),\qquad T_{ij}=\sum_{a=1}^3 v_a^i u_a^j .
\]
The relations at powers one and two of the cubes give $h=bv$ for a nonzero real $b$. Put $C=T_{08}$ and $D=14T_{26}$. The harmonic $y_{\perp}^6(14h^2-|y_{\perp}|^2)$, with $y_{\perp}$ the complex horizontal coordinate, gives $b^2=C/D$, where both numbers are positive. Three more harmonic tests, obtained by multiplying $y_{\perp}^3$ by the respective factors
\[
 8h^2-\rho^2,\quad 80h^4-60h^2\rho^2+3\rho^4,\quad
 16h^5-20h^3\rho^2+3h\rho^4 ,
\]
have degrees five, seven and eight. Substitution gives
\[
\begin{aligned}
 0&=8CT_{23}-DT_{05},\\
 0&=80C^2 T_{43}-60CD T_{25}+3D^2T_{07},\\
 0&=16C^2 T_{53}-20CD T_{35}+3D^2 T_{17}.
\end{aligned}
\]

Here is the exact elimination, reproduced in \texttt{check\_ten} in \texttt{moments.py}. From each right side remove integer content and all factors from the list
\[
 x,\ y,\ 1-x,\ 1-y,\ x-y,\ 1+x+x^2,\ 1+y+y^2,\ x^2+xy+y^2 .
\]
None can vanish on the real domain in question. Call the resulting polynomials $f,g,j$ in display order. Their degrees in $y$ are $17,37,41$. The primitive gcd of $\operatorname{Res}_y(f,g)$ and $\operatorname{Res}_y(f,j)$ has degree $425$. Its factors at $-1,0,1$ have multiplicities $3,120,38$. After division by these powers the remaining degree-$264$ polynomial has zero real roots by a Sturm count on its square-free part. All operations use integers or rationals. A common finite root must annihilate both resultants even at a drop of leading degree. Thus $x=-1$, and interchanging the last two triangles gives $y=-1$ too, which contradicts distinctness. This excludes ten points without using centrality in the three-triangle step.

For $m=5,7$ the same skew test gives $\operatorname{rank}K\le2,4$ respectively by evenness of the rank. It does not imply alignment. In particular the preceding real elimination cannot simply be repeated for five or seven complex cubes.

\begin{proof}[Proof of Theorem~\ref{contrast}]
\emph{Which masses survive the reduction.}
At a finite endpoint the limiting central configuration of any colliding group retains exactly its original weights. At infinity even the provisional merging in Theorem~\ref{reduce} is unnecessary. If the smallest exponent of separation were $\gamma<2/3$, take a maximal cluster at that scale. All distances diverge, so $\gamma>0$. Its leading internal points are distinct and its external accelerations are $o(t^{-2\gamma})$. The relative accelerations are $O(t^{\gamma-2})=o(t^{-2\gamma})$, impossible by the internal virial. Thus all limiting points at infinity are distinct.

\smallskip\noindent\emph{Compactness for small contrasts.}
For each $8\le k\le N$ normalize the least mass to one and the greatest radius to one, allowing the central multiplier to vary. A sequence with mass ratios tending to one has a subsequence with convergent positions. The multiplier stays bounded. Indeed group the points by their limiting positions and use the acceleration of a group barycentre with nonzero limiting radius. Internal forces cancel and the intergroup forces are bounded. A collision in this limit is impossible. The internal virial of a coalescing group about its own barycentre would diverge in magnitude, whereas the total accelerations and external accelerations are bounded. The weighted centre and the harmonic equations pass to the limit. Lemma~\ref{axisfilter} excludes that equal-weight limit. Taking a common small neighbourhood for the finitely many sizes, and using Lemmas~\ref{thirds} and~\ref{small} for the others, proves the upper bound. This argument supplies no numerical value for $\epsilon_N$.

\smallskip\noindent\emph{A single exception.}
Suppose all harmonic moments through $d(N)$ are polynomial. At infinity or a total collision the lemma leaves only $N=3m+1$ even, with its stated triple structure. Indeed an odd size has the extra degree, and the three-triangle calculation excludes ten. For a partial collision let $k$ be the smallest nonsingleton size and $h$ the number of nonsingleton groups. Use degree $d(k)$ on a smallest group as in Theorem~\ref{reduce}. If the test fails, $k\ge8$ is even, $k\equiv1\pmod3$, and every smallest group must contain the exceptional mass. There is only one such group. Use degree $k$ there instead. The first fractional exponent in the simultaneous-collision argument now costs at most $h(k-1)+1\le N-1$ for $h\ge2$, and at most $k\le N-1$ for a single proper group. Thus no partial collision survives. For $N\equiv4\pmod6$ the same proof with degree $N$ excludes the last triple arrangement too. The centred polygons of Theorem~\ref{bounded} attain degree $N-1$. Their central mass is arbitrary, and it may be taken arbitrarily close to the common mass.
\end{proof}

\smallskip\noindent\textbf{Stability under perturbing the weights.}
For any fixed list with one exception, the bound just proved persists in a neighbourhood of the list, even if all weights become distinct. Otherwise take violating lists tending to it and pass to a subsequence with the same type of endpoint, the same cluster partition and the same labels. At infinity retain all labels. At a finite end with $h$ nonsingleton groups, use on each smallest group the degree $k$ if $h=1$ and $k<N$, and $k-1$ if $h>1$. In the latter case if the minimum is unique one may use $k$ since $N\ge hk+h-1$ and $h(k-1)+1\le N-1$. For repeated minima choose a smallest group missing the exceptional label. Groups through seven are excluded directly by Theorem~\ref{reduce} and its proof. Thus the required vanishing on the selected group follows by the same degree counts. For a total collision or infinity use the full degree being tested. Compactness as above passes these equations to the limiting list. Lemma~\ref{axisfilter} and the ten-point elimination give the same contradiction.

\section{Mass ratios approaching the boundary}\label{boundary}

\begin{theorem}\label{ends}
The following additional bounds hold on arbitrary collision-free arcs.
\begin{enumerate}
\item For eight bodies some moment of degree at most seven is not polynomial whenever the ratio of the largest to the smallest mass is sufficiently large. Degree seven is attained in that class.
\item For $N=16,22$ with one exceptional mass, some moment of degree at most $N-1$ is not polynomial when the exceptional-to-common mass ratio is sufficiently small or sufficiently large. Degree $N-1$ is attained for each such list. Together with Theorem~\ref{contrast}, this confines any violations to a compact set of positive ratios separated from one.
\item For each fixed $N\ge8$ assertion \eqref{assertion} holds if the masses in decreasing order have all adjacent ratios sufficiently large.
\end{enumerate}
The ratio cutoffs here are existential and may depend on $N$.
\end{theorem}

\begin{proof}
\emph{Limits with vanishing masses.}
Consider a sequence of normalized central configurations as forced by Theorem~\ref{reduce}, retaining the full list at infinity as in Theorem~\ref{contrast}. Rescale the selected group to total mass one and greatest radius one, and pass to limits of all positions and weights. Call a label heavy if its limiting weight is positive. As before, take the barycentre equation of a group converging to the same nonzero point. Even for a group whose total mass tends to zero, the acceleration is a convex average of the external accelerations. Thus $\kappa$ stays bounded. The internal virial as above prevents two heavy labels coalescing. The limiting heavy points satisfy the harmonic tests with their positive weights. In particular, if there are two to seven heavy labels, Lemmas~\ref{thirds} and~\ref{small} exclude them, since degree seven is available.

If only one label is heavy, it tends to zero by centring. Every other point must tend to the unit sphere. To see this, at a nonzero limiting position $x$ the barycentre equation gives $\kappa x\to x/|x|^3$ because all other exterior masses vanish except the heavy one. Hence $\kappa\to1$ and $|x|=1$. If some light labels tend to zero, group them with the heavy point. External forces on this group have a common Lipschitz bound on a small ball. Write $d_*$ for the largest distance from a light member of this group to the heavy point and $\sigma$ for their total light mass. The absolute internal virial is at least $\sigma/(2d_*)$ eventually. By the central equations and the Lipschitz bound it is at most a constant times the group inertia about its barycentre, at most a constant times $\sigma d_*^2$. This is impossible.

Let $\epsilon$ now denote the total light mass. The heavy position is $O(\epsilon)$. Divide the moments of degree $l\ge2$ by $\epsilon$ and pass to a further subsequence. We obtain a probability measure on the unit sphere with the same vanishing tests from degree two onwards, using the limits of the normalized light weights. Repeated directions and zero limiting weights are allowed. The degree-one test need not survive.

\smallskip\noindent\emph{A spherical bound.}
Write $P_l$ for the Legendre polynomials normalized at one. We use the positive kernel method for prescribed harmonic degrees, as in \cite{Zhu}, allowing arbitrary positive weights. Define
\[
 F=1+\frac{499}{50000}(-75P_1+252P_2+135P_4+177P_5+204P_7).
\]
This polynomial is positive on $[-1,1]$ and $F(1)>7.91$. Positivity follows by its positive value at zero and zero Sturm root count on the interval, reproduced in \texttt{shell\_tests}. For unit directions $v_i$ and probability weights $p_i$, the double sum of $P_l(v_i\cdot v_j)$ with weights $p_ip_j$ is nonnegative by the addition theorem and zero in a vanishing degree. Thus
\[
 F(1)\sum p_i^2\le\sum_{i,j}p_ip_j F(v_i\cdot v_j)\le1 .
\]
The negative coefficient at degree one handles the missing constraint. At least eight light directions are needed. This excludes every boundary sequence for eight bodies, since a proper colliding group would have at most seven members. Hence the first assertion follows by contradiction and the centred heptagon. For the third, a sequence with every adjacent ratio tending to infinity retains this property on any selected sublist. After normalization it has one heavy point, and after removing that point and renormalizing, just one light point has positive limiting weight. This contradicts the same bound.

\smallskip\noindent\emph{Five and seven triangles.}
It remains to prove the second assertion. By Theorem~\ref{contrast} only the full triangle arrangement needs consideration. If the exceptional-to-common mass ratio tends to zero, the $N-1$ heavy positions are distinct, equally weighted and satisfy the tests through $N-1$. Lemma~\ref{axisfilter} excludes this limit. In the opposite limit, all $3m$ light points tend to the unit sphere with equal normalized weights. Choose the vertical direction along the distinguished point before taking limits. Each triple has a common limiting height $t_i$, allowing polar triples and coincidences. The zonal equations imply
\[
 \sum_{i=1}^m P_l(t_i)=0\qquad (2\le l\le3m,\quad 3\nmid l).
\]
We give the finite eliminations, so these contradictions can be checked without an optimization or a root-separation assumption.

Put $p_0=m$, $p_j=\sum t_i^j$, $e_0=1$. Up to $m$ retain $p_1,p_3$ and also $p_6$ when $m=7$ as variables. Determine all other $p_j$ successively from the degree-$j$ zonal equation, whose leading coefficient is nonzero. Use Newton's recurrence
\[
 j e_j=\sum_{a=1}^j(-1)^{a-1} e_{j-a}p_a\quad (1\le j\le m),\qquad
 p_j=\sum_{a=1}^m(-1)^{a-1} e_a p_{j-a}\quad(j>m).
\]
For $l>m$ let $f_l$ be the primitive polynomial after substituting these values into the zonal sum and clearing rational denominators. Write $[f,g]_x=\operatorname{Res}_x(f,g)$. Up to nonzero rational factors the gcds are
\[
\begin{aligned}
 m=5:\quad&\gcd([f_7,f_8]_{p_3},[f_7,f_{10}]_{p_3})=1,\\
 m=7:\quad&g_j=[f_8,f_j]_{p_6}\quad(j=10,11,13),\\
 &\gcd([g_{10},g_{11}]_{p_3},[g_{10},g_{13}]_{p_3})=(15p_1^2+7)^2 .
\end{aligned}
\]
Both exclude real solutions. The routines \texttt{latitude} and \texttt{latitude\_tests} implement these recurrences and gcds exactly. Compactness gives the claimed exclusions of both ends, and centred polygons attain the degree.
\end{proof}

\begin{proposition}\label{shell}
In the unrestricted eight-body problem a configuration required by Theorem~\ref{reduce} for polynomial moments through degree seven cannot have all radii in $[1-10^{-5},1]$ after normalizing the greatest radius to one.
\end{proposition}
\begin{proof}
Write the points as $r_i v_i$, use probability weights $p_i$, and put $\delta=10^{-5}$. For $l=1,2,4,5,7$, the weighted sum of $r_i^lP_l(v_i\cdot v)$ vanishes for every unit $v$. Dropping $r_i^l$ costs at most $l\delta$ since $|P_l|\le1$. For $F=1+\sum a_lP_l$ above, testing at $v_i$ gives
\[
 p_i\le (1+\delta\sum l|a_l|)/F(1)<0.127 .
\]
Consequently all weights exceed $0.11$. Choose $p_i\ge1/8$.

The matrix $M_{jk}=\sqrt{p_jp_k}\,K(v_j\cdot v_k)$ with $K=1+5P_2$ is positive semidefinite of rank at most six by the addition theorem. Its trace is six. Since $K^2=6+(120P_2+90P_4)/7$, we have $\operatorname{tr}M^2\le6+30(4\delta)^2$. Indeed each double sum of $P_l$ is the squared norm of the weighted sum of unit feature vectors with Gram matrix $P_l(v_j\cdot v_k)$. The corresponding sum with factors $r_j^l$ is zero, so the norm is at most $l\delta$. Padding the spectrum to six entries, the sum of squared deviations from one is below $10^{-6}$. Thus $1.001I-M$ is positive semidefinite. Its two-by-two minors imply for $j\ne i$
\[
 K(v_i\cdot v_j)^2\le (1.001/p_i-6)(1.001/p_j-6)<K(0.73)^2,
\]
and hence $|v_i\cdot v_j|<0.73$. Now use
\[
 G=1+(3P_1-19P_2-46P_4+68P_5+78P_7)/10 .
\]
It is positive on $[-0.73,0.73]$ by the same Sturm test. The weighted row at $v_i$ is at least $G(1)/8=9.4/8$ but at most $1+\delta\sum l|[P_l]G|<1.002$, where $[P_l]G$ denotes its Legendre coefficient. This contradiction proves the assertion.
\end{proof}

\section{What remains open}\label{open}

\begin{enumerate}
\item \emph{Unequal lists from eight bodies.} Theorem~\ref{reduce} leaves central configurations of $k\ge8$ points in space with vanishing harmonic moments in the degrees \eqref{filter}. At $k=8$ these are $43$ scalar equations for the degrees $1,2,4,5,7$. Eight weighted points have $27$ parameters up to rotation, dilation and a common factor of the masses, before centrality is imposed. We searched numerically for solutions without imposing centrality. The residual is the sum over these degrees of the squared norm of the moment, each divided by the square of $\sum_i\mu_i|b_i|^l$. In $200$ runs its least value was $0.013$ for mass ratios up to $20$ and $0.0026$ for ratios up to $400$, in both cases at the largest ratio allowed. The same search recovers the tetrahedral and icosahedral control zeros to rounding error, using degrees $1,2$ and $1,2,4,5$, respectively. These controls use fewer equations than the eight-point search. This supports \eqref{assertion} at $N=8$ and proves nothing.
\item \emph{One exceptional mass with $N\equiv4\pmod6$, $N\ge28$, and intermediate ratios at $N=16,22$.} The remaining candidates are the triangle arrangements of Theorem~\ref{contrast}.
\item \emph{Odd $N$ with unequal masses.} The bound $N$ and the examples of degree $N-1$ differ by one.
\item \emph{The general bound.} We do not know whether $D(N)$ in Theorem~\ref{finite} can be replaced by $N$ for all masses when $N\ge9$. The method of Lemma~\ref{eight} stops there. For nine points and degrees through nine the matrix still has six rows, and a simple direction gives eight nodes, so the kernel always has dimension at least two.
\item \emph{Explicit constants.} The mass ratio cutoffs in Theorems~\ref{contrast} and~\ref{ends} come from compactness.
\end{enumerate}

\smallskip\noindent\textbf{Reproduction.}
The source archive includes three mathematical scripts and the PDF build script. The script \texttt{eight.py} checks the identities in the proof of Lemma~\ref{eight}. The script \texttt{moments.py} carries out the exact eliminations used in Sections~\ref{sec:contrast} and~\ref{boundary} with integer resultants, rational greatest common divisors and Sturm counts. These are part of the proofs. It also checks the degree counts, the rhombus, the polygons and the projection arguments on finite examples. The script \texttt{search.py} is the numerical search of Section~\ref{open}. It does not enter a proof.

\medskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\enlargethispage{22pt}

\begin{thebibliography}{99}\setlength{\itemsep}{0pt}\setlength{\baselineskip}{9.6pt}
\bibitem{B} W. B. Bonnor, Do freely falling bodies radiate?, \emph{Nature} \textbf{263} (1976), 301. \doi{10.1038/263301a0}.
\bibitem{Bd} W. B. Bonnor, Non-radiative solutions of Einstein's equations for dust, \emph{Comm. Math. Phys.} \textbf{51} (1976), 191--199. \doi{10.1007/BF01617918}.
\bibitem{Rh} M. Corbera, J. M. Cors, J. Llibre and E. P\'erez-Chavela, Trapezoid central configurations, \emph{Appl. Math. Comput.} \textbf{346} (2019), 127--142. \doi{10.1016/j.amc.2018.10.066}.
\bibitem{Coste} M. Coste, \href{https://perso.univ-rennes1.fr/michel.coste/polyens/SAG.pdf}{\emph{An Introduction to Semialgebraic Geometry}}, Institut de Recherche Math\'ematique de Rennes, 2002, Ch.~2.
\bibitem{DPS} F. Diacu, E. P\'erez-Chavela and M. Santoprete, Saari's conjecture for the collinear $n$-body problem, \emph{Trans. Amer. Math. Soc.} \textbf{357} (2005), 4215--4223. \doi{10.1090/S0002-9947-04-03606-2}.
\bibitem{EI} C. M. Hong, \emph{Einstein and Infeld's 1949 Proof of Gravitational Motion Can Be Repaired, but Its Expansion Cannot Keep Decaying at Infinity. An Obstruction in Every Admissible Coordinate System and a Universal Bound for the N-Body Problem}, Zenodo (2027). \doi{10.5281/zenodo.25907028}.
\bibitem{PPS} J. Pach, R. Pinchasi and M. Sharir, On the number of directions determined by a three-dimensional points set, \emph{J. Combin. Theory Ser. A} \textbf{108} (2004), 1--16. \doi{10.1016/j.jcta.2004.04.010}.
\bibitem{QL} C.-K. Qiao and S.-Y. Liu, Collisions of multiple black holes: a numerical relativity study, \href{https://arxiv.org/abs/2610.09336}{arXiv:2610.09336} (2026).
\bibitem{S} D. G. Saari, On bounded solutions of the $n$-body problem, in \emph{Periodic Orbits, Stability and Resonances}, Reidel, Dordrecht, 1970, pp.~76--81. \doi{10.1007/978-94-010-3323-7\_7}.
\bibitem{Th} K. S. Thorne, Multipole expansions of gravitational radiation, \emph{Rev. Mod. Phys.} \textbf{52} (1980), 299--339. \doi{10.1103/RevModPhys.52.299}.
\bibitem{Ti} P. Tibboel, A proof of Saari's conjecture, \href{https://arxiv.org/abs/2212.09718}{arXiv:2212.09718}, 2022.
\bibitem{THA} Y. Torigoe, K. Hattori and H. Asada, Gravitational wave forms for two- and three-body gravitating systems, \emph{Phys. Rev. Lett.} \textbf{102} (2009), 251101. \doi{10.1103/PhysRevLett.102.251101}.
\bibitem{TM} N. L. Tsitsas and P. A. Martin, Finding a source inside a sphere, \emph{Inverse Problems} \textbf{28} (2012), 015003, \S3.3. \doi{10.1088/0266-5611/28/1/015003}.
\bibitem{Zhu} Y. Zhu, E. Bannai, E. Bannai, K.-T. Kim and W.-H. Yu, \href{https://www.combinatorics.org/ojs/index.php/eljc/article/view/v24i2p14}{On spherical designs of some harmonic indices}, \emph{Electron. J. Combin.} \textbf{24} (2017), no.~2, P2.14.
\end{thebibliography}
\end{document}